\documentclass[11pt,a4paper]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\OO}{\mathcal O}
\newcommand{\g}{\mathfrak g}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Wr}{\operatorname{Wr}}
\newcommand{\red}{\mathrm{red}}
\title[Full harmonic two-spheres in even-dimensional spheres]{The space of full harmonic two-spheres in an even-dimensional sphere}
\author{Akihiro Maeda}
\date{\today}
\begin{document}
\begin{abstract}
Let $X_d$ be the space of linearly full harmonic maps from the two-sphere to the round sphere $S^{2n}$ of area $4\pi d$ and fixed spin, viewed as a space of horizontal holomorphic curves in the twistor space. We prove that $X_d$ is smooth and irreducible, of complex dimension $2d+n^2$, whenever it is nonempty. Smoothness holds at every point, whatever the ramification of the map. As a consequence every Jacobi field of the energy along a full harmonic two-sphere is integrable, the area nullity is $4d+2n^2-6-2b$ for total branching order $b$, and the Morse index is $(n-1)(4d-n)$. Thus the lower bound for the nullity and the upper bound for the index found by Ball and Madnick are always attained. We also determine when ramification prescribed at one or two points can be realized, and show that the resulting loci are irreducible of the expected codimension.
\end{abstract}
\maketitle

\section{Introduction}
\subsection{Results}
Let $n\ge2$. A harmonic map $\varphi:S^2\to S^{2n}$ into the unit sphere is \emph{full} if its image spans $\RR^{2n+1}$. Its area is $4\pi d$ for an integer $d$, and it has a lift to a horizontal holomorphic curve in the twistor space, the Grassmannian $Z$ of maximal isotropic $n$-planes in $V=\CC^{2n+1}$ \cite{Calabi,Barbosa,F}. The lift is unique once one of the two choices of spin, exchanged by the antipodal map, is fixed. We write $X_d$ for the scheme of full horizontal holomorphic maps $\PP^1\to Z$ of degree $d$ with respect to the spinor line bundle. The parametrizations of the source and the target are retained. The scheme structure is given by the horizontal equation, see Section~\ref{sec:flag}.

\begin{maintheorem}\label{th:A}
The linearization of the horizontal equation is surjective at every point of $X_d$. Hence $X_d$ is smooth, of pure complex dimension $2d+n^2$ when it is nonempty.
\end{maintheorem}

\begin{maintheorem}\label{th:B}
$X_d$ is nonempty if and only if $d\ge n(n+1)/2$, and it is then irreducible. In particular it is a connected complex manifold.
\end{maintheorem}

The next theorem translates Theorem~\ref{th:A} into statements on the second variation. Let $i_E,n_E$ be the index and nullity of the energy and $i_A,n_A$ those of the area.

\begin{maintheorem}\label{th:C}
Let $\varphi:S^2\to S^{2n}$ be a full harmonic map of area $4\pi d$ and total branching order $b$. Every Jacobi field of the energy along $\varphi$ is tangent to a smooth family of harmonic maps, and
\[
 n_E=4d+2n^2,\qquad n_A=4d+2n^2-6-2b,\qquad i_E=i_A=(n-1)(4d-n).
\]
\end{maintheorem}

To state the last main theorem we recall that the lift has a flag of osculating bundles $P_1\supset P_2\supset\cdots\supset P_n$, each of which is a holomorphic curve in an isotropic Grassmannian. Let $B_j$ be the ramification divisor of $P_j$. Thus $B_1$ is the branching divisor of $\varphi$, and $B_n$ is the ramification divisor of the directrix. We record the ramification at $x\in\PP^1$ by the partition
\begin{equation}\label{eq:label}
 \lambda(x)=\sum_{j=1}^n(\ord_xB_j)\,\omega_{n+1-j},\qquad \omega_k=(1^k),
\end{equation}
with at most $n$ rows. The total number of boxes is $\sum_x|\lambda(x)|=D$, where
\[
 D=2d-n(n+1).
\]

\begin{maintheorem}\label{th:D}
Let $p\ne q$ be points of $\PP^1$ and $\alpha,\beta$ partitions with at most $n$ rows, possibly empty. Put $m=D-|\alpha|-|\beta|$. The closed locus in $X_d$ where $\lambda(p)\supseteq\alpha$ and $\lambda(q)\supseteq\beta$ is nonempty if and only if $m\ge|\alpha\mathbin{\triangle}\beta|$. It is then irreducible of codimension $|\alpha|+|\beta|$. At its general point $\lambda(p)=\alpha$, $\lambda(q)=\beta$, and there are $m$ further ramification points, each with label a single box.
\end{maintheorem}

Here $\alpha\mathbin{\triangle}\beta$ is the set of boxes in exactly one of the two diagrams. Theorem~\ref{th:B} is the case $\alpha=\beta=\emptyset$. For three points irreducibility fails for every $n$, see Proposition~\ref{prop:three}. In Section~\ref{sec:boundary} we deduce that the complement of the generic ramification pattern consists of exactly two irreducible divisors when $D\ge4$, and that the locus of branched maps is irreducible of codimension $n-1$ when $D\ge2n$ and empty otherwise.

\subsection{Relation to earlier work}
\emph{Dimension and smoothness.} Fern\'andez \cite{F} proved that $X_d$ has pure dimension $2d+n^2$, as conjectured by Bolton and Woodward. His theorem does not exclude singular points. Smoothness was known for $d=n(n+1)/2$ and, if $n=2$, for $d\le6$ \cite{BF}. For $n=2$ and all $d$ it is proved in \cite{M}, together with the case $n=2$ of Theorem~\ref{th:C}. The present paper extends these results to all $n$. For $n=2$ the interpolation problem mentioned below has no obstruction, and rotations are not needed.

\emph{Jacobi fields, nullity and index.} Lemaire and Wood \cite{LW} showed that Jacobi fields along harmonic two-spheres in $S^4$ that are not full need not be integrable. So fullness is essential in Theorem~\ref{th:C}. For $n=2$ the correspondence between Jacobi fields and infinitesimal horizontal deformations is known, see the survey \cite{BFW}, where its extension to higher dimensions is mentioned as open. Section~\ref{sec:jacobi} provides it for full maps. Ball and Madnick \cite{BM} found upper and lower bounds for the area index and nullity. The bounds coincide, and give the values in Theorem~\ref{th:C}, when $B_1=\cdots=B_{n-1}=0$. The new information in Theorem~\ref{th:C} is that the same formulas hold for arbitrary ramification. For superminimal surfaces of positive genus we refer to \cite{C} and \cite{BM}.

\emph{Connectedness and irreducibility.} Kotani \cite{K} proved that the space of all harmonic two-spheres of given area in $S^{2n}$ is connected, and Furuta, Guest, Kotani and Ohnita \cite[Theorems 1.5 and 1.6]{FGKO} treat the subspaces of fixed spin and of maps that are not full.
Fern\'andez \cite[Theorem 5.1]{F03} gave another proof of the connectedness, for superminimal surfaces of any genus, by deforming a given map to one that is not full. These spaces contain the maps that are not full, and the deformations leave the open subset $X_d$. So the results do not imply that $X_d$ is connected. For $n=2$ the irreducibility of $X_d$ is due to Verdier and Loo \cite{Ve,Lo}. We have not found Theorem~\ref{th:B} in the literature for $n\ge3$.

\emph{Prescribed ramification.} If the ramification is prescribed at all points, the existence of a map is equivalent to the existence of an invariant in a tensor product of representations of $\mathfrak{sp}_{2n}$. This is contained in \cite[Theorem 4.5]{LMV}, and the criterion in Theorem~\ref{th:D} is a combinatorial consequence. The irreducibility statements appear to be new.

\subsection{Method and logical dependence}
The proof of Theorem~\ref{th:A} descends through the osculating flag. At each stage one must interpolate prescribed jets by sections of a line bundle. The length of the jets can exceed what the degree of the line bundle permits, and the first case occurs for $n=3$ and $d=24$. The new point is that the local solutions providing the jets may be moved by infinitesimal rotations of the target, independently at each point. Lemma~\ref{lem:rot} says that these rotations supply exactly the missing Taylor coefficients. The proof is self-contained apart from the twistor correspondence.

Theorem~\ref{th:C} uses in addition the comparison of area and energy by Ejiri and Micallef \cite{EM}, and its index formula uses the theorem of Ball and Madnick \cite{BM} for maps with $B_1=\cdots=B_{n-1}=0$.

Theorems~\ref{th:B} and~\ref{th:D} use Theorem~\ref{th:A} only through the fact that $X_d$ has pure dimension $2d+n^2$, which is also due to Fern\'andez \cite{F}. They rest on the theorem of Lu, Mukhin and Varchenko \cite{LMV} relating self-dual spaces of polynomials to Gaudin models of type $C_n$. Our contribution there is the transitivity of the monodromy of the quadratic Gaudin Hamiltonians, Theorem~\ref{th:mono}. Theorems~\ref{th:A} and~\ref{th:C} are independent of this second part.

\section{The osculating flag}\label{sec:flag}
\subsection{Bundles and degrees}
Let $C=\PP^1$, $K=K_C$, $N=2n+1$, and let $V=\CC^N$ carry its standard symmetric form $\langle\,,\rangle$. Put $G=\mathrm{SO}(V)$. For a holomorphic map $C\to Z$ let $P_1\subset V\otimes\OO$ be the pulled-back tautological bundle and $P_0=P_1^\perp$. The map is \emph{horizontal} if $\partial P_1\subset P_0$ in local coordinates. It is \emph{full} if no nonzero constant vector lies in every fiber of $P_1$, which corresponds to fullness of the harmonic map.

For a full horizontal map define $P_{i+1}$, $i\ge1$, as the kernel of the $\OO$-linear map $P_i\to K\otimes(P_{i-1}/P_i)$ induced by $\partial$. Inductively the target is a line bundle. The map is nonzero, since otherwise $P_i$ would be a constant subbundle. Thus $P_{i+1}$ is saturated of rank $n-i$, and $P_{n+1}=0$. Set
\[
 G_i=(P_i/P_{i+1})^*,\qquad a_i=\deg G_i\qquad(0\le i\le n).
\]
The line bundle $G_0$ is trivial by the orthogonal pairing. The induced maps on successive quotients are nonzero sections $c_i$ of $KG_iG_{i-1}^{-1}$ for $1\le i\le n$. Let $B_i$ be the divisor of $c_i$ and $b_i$ its degree. Since the square of the spinor line is $\det P_1^*$ we get
\begin{equation}\label{eq:deg}
 a_i=2i+\sum_{j\le i}b_j,\qquad 2d=\sum_{i=1}^na_i,\qquad D=2d-n(n+1)=\sum_{i=1}^n(n+1-i)b_i .
\end{equation}
In particular $D\ge0$, and $D$ is even.

\subsection{The horizontal equation}
Let $A_1$ be the pullback of $TZ$. Its sections are maps $h:P_1\to V/P_1$ with $\langle hs,t\rangle+\langle s,ht\rangle=0$, and there is an exact sequence
\begin{equation}\label{eq:A1}
 0\to G_0\otimes P_1^*\to A_1\to\textstyle\bigwedge^2P_1^*\to0 .
\end{equation}
Since $TZ$ is globally generated, the space of all maps $C\to Z$ of degree $d$ is smooth. Its dimension is $\chi(A_1)=2nd+n(n+1)/2$. For any such map the pairing $\langle\partial s,t\rangle$ on $P_1$ is $\OO$-bilinear and skew. It is a section of $F_1=K\otimes\bigwedge^2P_1^*$, and $X_d$ is locally the zero scheme of this section on the open set of full maps. On that set all summands of $P_1^*$ have positive degree, so $H^1(F_1)=0$ and the spaces $H^0(F_1)$ form a vector bundle of rank $2d(n-1)-n(n-1)/2$. The difference of the two dimensions is $2d+n^2$. Theorem~\ref{th:A} therefore follows once the linearization $H^0(A_1)\to H^0(F_1)$ is shown to be surjective.

\subsection{The directrix and its Wronskian}
Put $E_i=P_{n+1-i}$ for $1\le i\le n$, $E_0=0$ and $E_{N-i}=E_i^\perp$. Differentiating the orthogonality relations gives $\partial E_i\subset E_{i+1}$ for all $i$. The map $E_i/E_{i-1}\to K\otimes(E_{i+1}/E_i)$ is the negative transpose of the one with index $N-i$. Its divisor $C_i$ thus satisfies
\begin{equation}\label{eq:Ci}
 C_i=B_{n+1-i}\quad(1\le i\le n),\qquad C_{N-i}=C_i .
\end{equation}
All these maps are nonzero, so $(E_i)$ is the saturated osculating flag of the \emph{directrix} $E_1=P_n$. The directrix is a curve of degree $a_n=2n+\sum b_j$ which spans $\PP(V)$ and determines the lift.

Let $U\subset H^0(\OO(a_n))$ be the $N$-dimensional space spanned by the coordinates of the directrix, and let $0=e_0<\cdots<e_{N-1}$ be its vanishing orders at a point $x$. Then
\begin{equation}\label{eq:orders}
 e_i-e_{i-1}-1=\ord_xC_i\quad(1\le i<N),\qquad \operatorname{div}\Wr(U)=N\sum_{j=1}^nB_j .
\end{equation}
Indeed, by the Vandermonde determinant the least order of a $k\times k$ minor of the first $k$ derivative rows is $\sum_{i<k}(e_i-i)$. In a frame adapted to the flag the $i$th derivative of a local generator has leading component the product of the first $i$ derivative coefficients, so the same number is $\sum_{i=1}^{k-1}(k-i)\ord_xC_i$. Second differences give the first identity. For $k=N$ the symmetry in \eqref{eq:Ci} gives the second.

\begin{lemma}\label{lem:orbits}
For a fixed value of the divisor $\sum_jB_j$ there are only finitely many $G$-orbits of full horizontal maps. Each orbit has trivial stabilizers and dimension $n(2n+1)$.
\end{lemma}
\begin{proof}
The divisor determines $a_n$ and $\Wr(U)$ up to scalar. On the Grassmannian of $N$-dimensional subspaces of $H^0(\OO(a_n))$ the Wronski map is given by a linear system in the Pl\"ucker coordinates. It has no base points, by the Vandermonde determinant for a basis with distinct vanishing orders. Hence it is a finite morphism, and only finitely many $U$ occur.

Two directrices with the same $U$ are related by some $A\in\mathrm{GL}(V)$, which also relates the osculating hyperplanes. These are the polars of the points of the directrices. Hence $A^tA$ preserves every line of the first directrix. An irreducible spanning curve is not contained in a finite union of proper eigenspaces, so $A^tA$ is scalar. As $N$ is odd, $A$ can be rescaled into $G$. The same argument shows that stabilizers are trivial.
\end{proof}

\section{The filtered linearization}\label{sec:lin}
The linearization of the horizontal equation at a horizontal map is
\[
 (D_1h)(s,t)=\langle\partial(hs),t\rangle+\langle\partial s,ht\rangle ,
\]
where $hs,ht$ are lifted to $V$ locally. The result does not depend on the lifts by horizontality, and it is $\OO$-bilinear and skew in $s,t\in P_1$ by the infinitesimal isotropy of $h$. Its symbol is the projection $A_1\to\bigwedge^2P_1^*$ of \eqref{eq:A1}. Put
\[
 A_i=\textstyle\bigwedge^2P_{i-1}^*\ (2\le i\le n),\qquad F_i=K\otimes\bigwedge^2P_i^*\ (1\le i\le n),
\]
so that $F_n=0$. Restriction of forms gives surjections $A_i\to A_{i+1}$ and $F_i\to F_{i+1}$ for $i<n$, where $A_1\to A_2$ is the map in \eqref{eq:A1}. Their kernels are
\[
 H_i=G_{i-1}\otimes P_i^*,\qquad M_i=KG_i\otimes P_{i+1}^* .
\]

\begin{lemma}\label{lem:filt}
The operator $D_1$ induces first-order operators $D_i:A_i\to F_i$ compatible with these surjections. For $i<n$ the restriction of $D_i$ to $H_i$ is $\OO$-linear and factors as
\[
 H_i\longrightarrow G_{i-1}\otimes P_{i+1}^*\xrightarrow{\ \pm c_i\ }M_i ,
\]
the first map being restriction. Its kernel is $L_i=G_{i-1}G_i$ and its image is $M_i(-B_i)\cong G_{i-1}\otimes P_{i+1}^*$.
\end{lemma}
\begin{proof}
A section of $H_1$ is a variation with values in $P_0/P_1$. Differentiating $\langle hs,t\rangle=0$ shows that $D_1h$ is the wedge product of $h$ with $c_1:P_1\to K\otimes P_0/P_1$. This is the assertion for $i=1$. If $s,t\in P_2$, then $\partial s,\partial t\in P_1$. With $\alpha(s,t)=\langle hs,t\rangle$ we get
\[
 (D_1h)(s,t)=\partial(\alpha(s,t))-\alpha(\partial s,t)-\alpha(s,\partial t).
\]
For $s,t\in P_i$ the right side involves only the restriction of $\alpha$ to $P_{i-1}$, and defines $D_i$. If $\alpha$ vanishes on $P_i$, only the classes of $\partial s,\partial t$ modulo $P_i$ matter. They are given by $c_i$ and vanish on $P_{i+1}$.
\end{proof}

For $i\ge2$ the line bundle $L_i\subset A_i$ consists of the forms on $P_{i-1}$ which come from the rank two quotient $P_{i-1}/P_{i+1}$. We also put $L_n=A_n=G_{n-1}G_n$.

\section{Interpolation and rotations}\label{sec:rot}
For an effective divisor $S$ let $S_\red$ be its support with multiplicity one. Define
\begin{equation}\label{eq:ST}
 S_1=0,\qquad S_{i+1}=S_i+B_i+(S_i+B_i)_\red,\qquad T_i=2\sum_{j<i}B_j+B_i .
\end{equation}
The descent of Section~\ref{sec:proofA} requires agreement with local solutions modulo $S_i$. On the other hand \eqref{eq:deg} gives $\deg L_i=4i-2+\deg T_i$, so that
\begin{equation}\label{eq:van}
 H^1(L_i(-T))=0\qquad\text{for every effective }T\le T_i .
\end{equation}
Jets of $L_i$ modulo $T_i$ can therefore be interpolated globally. The divisor $S_i$ can be larger than $T_i$ at some points. For instance, if $n=3$ and $B_1$ consists of twelve simple points while $B_2=B_3=0$, then $d=24$, $\deg L_3=34$ and $\deg S_3=36$, so arbitrary jets modulo $S_3$ cannot be interpolated. The following lemma supplies the difference.

A constant alternating form $\omega$ on $V$ corresponds to a skew endomorphism of $V$, that is, to an infinitesimal rotation. By invariance the associated variation $h$ satisfies $D_1h=0$, and its image in $A_i$ is the restriction $\omega|_{P_{i-1}}$ for $i\ge2$.

\begin{lemma}\label{lem:rot}
Let $2\le i\le n$, $x\in C$, $s=\ord_xS_i$ and $t=\ord_xT_i$, and let $z$ be a coordinate centered at $x$. For every germ $\sigma$ of a section of $L_i$ at $x$ with $\ord_x\sigma\ge t$ there is a constant alternating form $\omega$ on $V$ such that $\omega|_{P_{i-1}}\equiv\sigma$ modulo $z^sA_i$.
\end{lemma}

\begin{proof}
We may assume $s>t$. Put $m_j=\ord_xB_j$. Then $m_j>0$ for some $j<i$. Let $f$ be the least such $j$ and let $M=\sum_{j<i}m_j$. By \eqref{eq:ST}
\[
 s=i-f+M,\qquad t=2M+m_i .
\]
Define $r_f=0$ and $r_j=r_{j-1}+1+m_j$ for $f<j\le n$. Then $r_{i-1}=s-1-m_f$ and $r_i=(i-f)+M-m_f+m_i$.

\emph{Step 1: leading terms.} Choose a local frame $e_1,\ldots,e_n$ of $P_1$ such that $e_j,\ldots,e_n$ is a frame of $P_j$ for each $j$. For $j\ge2$ we have
\begin{equation}\label{eq:frame}
 e_j'=c_je_{j-1}+\sum_{h\ge j}u_{hj}e_h,\qquad c_j=\gamma_jz^{m_j}+O(z^{m_j+1}),\quad\gamma_j\ne0 .
\end{equation}
Let $\epsilon_1,\ldots,\epsilon_n$ be linear forms on $V$ with $\epsilon_a(e_j(0))=\delta_{aj}$. For $f\le a\le j$ we claim
\begin{equation}\label{eq:lead}
 \epsilon_a(e_j(z))=h_{aj}z^{r_j-r_a}+O(z^{r_j-r_a+1}),\qquad h_{aj}=\prod_{c=a+1}^{j}\frac{\gamma_c}{r_c-r_a}.
\end{equation}
For $j=a$ this is clear. For $j>a$ the function $\epsilon_a(e_j)$ vanishes at $0$, and we integrate \eqref{eq:frame}. The term with $c_j$ raises the order by $1+m_j$, and the terms with $h\ge j$ raise it by at least one. Hence the lower bounds $r_j-r_a$ for the orders are preserved by the integral equation, and the coefficient of $z^{r_j-r_a}$ comes only from $c_je_{j-1}$. This proves \eqref{eq:lead} by induction. We set $h_{aj}=0$ for $a>j$. This is consistent with \eqref{eq:lead}, as the exponent is then negative.

\emph{Step 2: the forms used.} Fix $k$ with $t\le k<s$ and put
\[
 q=r_{i-1}+r_i-k,\qquad l=\max\{j\ge i:\ r_j-r_i+k<s\}.
\]
Consider the forms $\epsilon_a\wedge\epsilon_b$ with $f\le a<b\le l$ and $r_a+r_b=q$, which we call admissible. By \eqref{eq:lead} the value of such a form on $(e_{i-1},e_j)$, $j\ge i$, has order at least $k+r_j-r_i$, and its coefficient at this order is
\begin{equation}\label{eq:minor}
 h_{a,i-1}h_{bj}-h_{b,i-1}h_{aj} .
\end{equation}
This is also correct if one of the exponents in \eqref{eq:lead} is negative. In that case the actual order is strictly larger than the predicted one and the product of coefficients is zero.

\emph{Step 3: there are at least $l-i+1$ admissible forms.} Let $y$ run through the integers with $q/2<y\le r_i$ together with $r_{i+1},\ldots,r_l$, and put $x=q-y$. Since $q=2r_i-1-m_i-k$ there are $\lfloor(k+m_i)/2\rfloor+1+(l-i)$ such $y$. An admissible form results if both $x$ and $y$ belong to $\{r_f,\ldots,r_l\}$. By the definition of $l$ we have $r_l\le r_i+s-k-1$, hence $x\ge r_{i-1}-s+1=-m_f$. So $x$ is negative for at most $m_f$ values of $y$. If $x\ge0$, both $x$ and $y$ lie in $\{r_f,\ldots,r_l\}$ unless one of them is among the $r_i-(i-f)=M-m_f+m_i$ integers in $[0,r_i]$ which are not of the form $r_a$. Since $x<q/2<y$, each of these integers excludes at most one $y$. The number of admissible forms is thus at least
\[
 \Big\lfloor\frac{k+m_i}2\Big\rfloor+1+(l-i)-m_f-(M-m_f+m_i)\ \ge\ l-i+1 ,
\]
because $k\ge2M+m_i$.

\emph{Step 4: the matrix \eqref{eq:minor}, with rows $i\le j\le l$ and columns the admissible pairs, has full row rank.} Put $\Pi_j(X)=\prod_{c=j+1}^l(r_c-X)$. Then $h_{aj}=h_{al}\,\Pi_j(r_a)\prod_{c=j+1}^l\gamma_c^{-1}$ for all $f\le a\le l$, including $a>j$. After division of rows and columns by nonzero factors, the entry in row $j$ and column $(a,b)$ becomes the value at $x=r_a$, $y=r_b$ of
\[
 Q_j(x,y)=\frac{\Pi_{i-1}(x)\Pi_j(y)-\Pi_{i-1}(y)\Pi_j(x)}{x-y} .
\]
This is a symmetric polynomial. On the line $x+y=q$ it is a polynomial in $xy$. Its degree in $xy$ is at most $l-i$, since $\Pi_{i-1}=\Pi_j\cdot R$ with $\deg R=j-i+1$ and $Q_j$ is $\Pi_j(x)\Pi_j(y)$ times the divided difference of $R$. The $l-i+1$ polynomials obtained in this way are linearly independent. To see this, evaluate at $x=r_c$, $y=q-r_c$ for $i\le c\le l$. Here $y\le q-r_i=r_{i-1}-k<r_i$, so $\Pi_{i-1}(y)\ne0$, while $\Pi_{i-1}(r_c)=0$. Thus the value of $Q_j$ is a nonzero multiple of $\Pi_j(r_c)$, which vanishes for $j<c$ and not for $j=c$. The evaluation matrix is triangular. Hence the $Q_j$ form a basis of the polynomials of degree at most $l-i$ in $xy$. The admissible pairs give at least $l-i+1$ distinct values of $xy$, and full row rank follows.

\emph{Step 5: conclusion.} In the given frame a section of $L_i$ has only the entry $(e_{i-1},e_i)$. Let $k=t,t+1,\ldots,s-1$ in turn. Before the step $k$ the entries $(e_{i-1},e_j)$, $j\ge i$, agree with those of $\sigma$ modulo $z^{\min(s,\,k+r_j-r_i)}$. For $k=t$ this holds with $\omega=0$. By Step 4 we can add a combination of admissible forms for $k$ which corrects the coefficient of $z^k$ in the entry $(e_{i-1},e_i)$ to that of $\sigma$ and cancels the coefficient of $z^{k+r_j-r_i}$ in the entries $(e_{i-1},e_j)$ for $i<j\le l$. Coefficients treated earlier do not change. For $j>l$ we have $k+r_j-r_i\ge s$, so the forms added do not affect the entry $(e_{i-1},e_j)$ modulo $z^s$. This proves the statement for $k+1$. In the end we obtain $\omega$ whose entries $(e_{i-1},e_j)$, $j\ge i$, agree with those of $\sigma$ modulo $z^s$.

It remains to consider $\omega(e_a,e_b)$ for $i\le a<b$. These functions vanish at $z=0$, because every admissible pair satisfies $r_a+r_b=q<r_{i-1}+r_i$. By \eqref{eq:frame} they satisfy a homogeneous linear system of differential equations with additional forcing terms $c_i\,\omega(e_{i-1},e_b)$, $b>i$. The entry $(e_{i-1},e_i)$ does not occur. The forcing terms vanish modulo $z^s$, and so do the solutions.
\end{proof}

\section{Proof of Theorem \ref{th:A}}\label{sec:proofA}
We need two vanishing statements. By \eqref{eq:van} we have $H^1(L_i)=0$. The bundle $G_{i-1}\otimes P_{i+1}^*$ is globally generated, since $P_{i+1}^*$ is a quotient of $V^*\otimes\OO$ and $\deg G_{i-1}\ge0$. The exact sequence $0\to L_i\to H_i\to M_i(-B_i)\to0$ of Lemma~\ref{lem:filt} therefore gives
\begin{equation}\label{eq:H1}
 H^1(H_i)=0,\qquad H^0(H_i)\to H^0(M_i(-B_i))\ \text{ is onto}\qquad(1\le i<n).
\end{equation}

Let $\eta_1\in H^0(F_1)$ and let $\eta_i$ be its image in $H^0(F_i)$. Near each point of the support of $S_n$ choose a holomorphic solution $h_1$ of $D_1h_1=\eta_1$. It exists because the symbol of $D_1$ is the projection to a direct summand, so the equation reduces to a linear ordinary differential equation. We allow ourselves to change $h_1$ later by restrictions of infinitesimal rotations, independently at each point. This does not affect the equation. Let $h_i$ be the image of $h_1$ in $A_i$.

We show by descending induction on $i$ that, after such a change, there is $u_i\in H^0(A_i)$ with $D_iu_i=\eta_i$ and $u_i\equiv h_i$ modulo $S_i$. For $i=1$ this proves the theorem.

\emph{The case $i=n$.} Here $F_n=0$ and $A_n=L_n$. By \eqref{eq:van} there is $u_n\in H^0(L_n)$ with $u_n\equiv h_n$ modulo $\min(S_n,T_n)$, the minimum being taken pointwise. By Lemma~\ref{lem:rot} a change of $h_1$ makes the difference vanish modulo $S_n$.

\emph{The step from $i+1$ to $i$.} By \eqref{eq:H1} we can lift $u_{i+1}$ to $v\in H^0(A_i)$. We first compare with local solutions. Near a point of $S_i+B_i$ let $v'$ be a local lift of $u_{i+1}$ with $v'\equiv h_i$ modulo $S_{i+1}$. Then $\eta_i-D_iv'=D_i(h_i-v')$ maps to zero in $F_{i+1}$, and it vanishes along $S_i+B_i$ because a first-order operator lowers the order of vanishing by at most one. By Lemma~\ref{lem:filt} it is the image of a section of $H_i(-S_i)$. Adding this section to $v'$ gives a local solution $w$ of $D_iw=\eta_i$ which lifts $u_{i+1}$ and satisfies $w\equiv h_i$ modulo $S_i$. Away from $S_i+B_i$ local solutions lifting $u_{i+1}$ exist since $c_i$ is invertible there.

As $v-w$ is a local section of $H_i$, the global section $\eta_i-D_iv$ lies in $M_i(-B_i)$. By \eqref{eq:H1} we can correct $v$ by a global section of $H_i$ to achieve $D_iv=\eta_i$. Now $v-w$ is a local section of $\ker(D_i|_{H_i})=L_i$. If $i=1$ we are done, since $S_1=0$. If $i\ge2$, by \eqref{eq:van} we can subtract a global section of $L_i$ from $v$ so that $v-w$ vanishes modulo $\min(S_i,T_i)$. By Lemma~\ref{lem:rot} a further change of $h_1$ by rotations changes $h_i$ modulo $S_i$ by the remaining difference. Then $u_i=v$ agrees with the new $h_i$ modulo $S_i$. The induction hypothesis for $i+1$ is not needed any more, so the change of $h_{i+1}$ is harmless.\qed

\begin{remark}
The kernel of $H^0(A_1)\to H^0(F_1)$ can be computed directly for explicit curves. We did this over a finite field for fourteen curves with $2\le n\le4$, including curves with $n=4$ and $d=62,74$ for which $\deg S_4>\deg L_4+1$. The dimension was $2d+n^2$ in each case. The script accompanies the paper. The computation is not used in the proofs.
\end{remark}

\section{Jacobi fields}\label{sec:jacobi}
We prove the assertions of Theorem~\ref{th:C} on integrability and nullity. Let $\varphi:C\to S^{2n}\subset\RR^{2n+1}$ be full and harmonic, with lift $P_1$, and extend the symmetric form complex bilinearly. The real line spanned by $\varphi$ is orthogonal to $P_1$ and $\overline{P_1}$.

\subsection{Isotropy to first order}
Let $\xi$ be a Jacobi field of the energy. We compute over the dual numbers with $\varphi_\varepsilon=\varphi+\varepsilon\xi$, $\varepsilon^2=0$. Then
\[
 \langle\varphi_\varepsilon,\varphi_\varepsilon\rangle=1,\qquad \partial_z\partial_{\bar z}\varphi_\varepsilon=-\sigma_\varepsilon\varphi_\varepsilon,\qquad \sigma_\varepsilon=\langle\partial_z\varphi_\varepsilon,\partial_{\bar z}\varphi_\varepsilon\rangle .
\]
Put $v_j=\partial_{\bar z}^j\varphi_\varepsilon$. We claim $\langle v_j,v_k\rangle=0$ unless $j=k=0$. We use induction on $j+k$. For $j,k\ge1$ the derivative $\partial_zv_j$ is a combination of $v_0,\ldots,v_{j-1}$. By the induction hypothesis $\langle v_j,v_k\rangle$ is antiholomorphic, and it transforms as a section of $\overline K^{\,j+k}$. Hence it is zero. The case $j=0$ follows by differentiating $\langle v_0,v_{k-1}\rangle$, which is constant.

\subsection{The lift of a Jacobi field}
Away from a finite set $\Sigma$ the vectors $v_1,\ldots,v_n$ at $\varepsilon=0$ form a basis of $P_1$. To see this, let $s$ be a holomorphic section of $P_1$. Then $\langle\partial_{\bar z}\varphi,s\rangle=0$, so $\partial_{\bar z}\varphi\in P_1$, and $\langle\partial_{\bar z}\varphi,\bar s\rangle=-\overline{\langle\varphi,\partial_zs\rangle}$. Thus $v_1$ is Hermitian orthogonal to $P_2$ and nonzero where $c_1\ne0$. If a section $v$ of $P_1$ is Hermitian orthogonal to $P_{j+1}$, then in the same way $\partial_{\bar z}v$ is orthogonal to $P_{j+2}$, and its pairing with $P_{j+1}/P_{j+2}$ is $-\bar c_{j+1}$ times the pairing of $v$ with $P_j/P_{j+1}$. The claim follows, with $\Sigma$ the set of zeros of $c_1,\ldots,c_n$.

Outside $\Sigma$ the span of $v_1,\ldots,v_n$ over the dual numbers is isotropic of rank $n$ and orthogonal to $\varphi_\varepsilon$. It is maximal isotropic in $\varphi_\varepsilon^\perp$, so it contains $v_{n+1}$. Therefore it is preserved by $\partial_{\bar z}$ and defines a holomorphic section $h$ of $A_1$ over $C\setminus\Sigma$. Since $\partial_zv_j$ lies in the sum of this span and the line of $\varphi_\varepsilon$, we have $D_1h=0$.

\begin{lemma}
The section $h$ extends holomorphically to $C$.
\end{lemma}
\begin{proof}
Let $s_1,\ldots,s_n$ be a holomorphic frame of $P_1$ near a point of $\Sigma$, and write $\partial_zs_a=\sum_bC_{ba}s_b+c_a\varphi$ with smooth coefficients. Put
\[
 \alpha_{ab}=\langle hs_a,s_b\rangle,\qquad g_a=\langle hs_a,\varphi\rangle=-\langle s_a,\xi\rangle .
\]
The functions $g_a$ are smooth across the point, and $\alpha_{ab}$ is holomorphic on the punctured disc. The equation $D_1h=0$ reads
\[
 \partial_z\alpha_{ab}=\sum_l(C_{la}\alpha_{lb}+C_{lb}\alpha_{al})+c_bg_a-c_ag_b .
\]
Hence $|\partial_z\alpha|\le\kappa(1+|\alpha|)$ with a constant $\kappa$ on a smaller punctured disc. Since $\alpha$ is holomorphic, its radial derivative satisfies the same bound. Gronwall's inequality, applied inwards from a fixed circle, shows that $\alpha$ is bounded. The pairings with $s_1,\ldots,s_n,\varphi$ identify $V/P_1$ with $P_0^*$, so $h$ is bounded and the singularity is removable.
\end{proof}

\subsection{Integrability and the energy nullity}
The extended section satisfies $D_1h=0$ and projects to $\xi$ by continuity. By Theorem~\ref{th:A} it is tangent to a curve in $X_d$. Projecting to $S^{2n}$ gives a family of harmonic maps tangent to $\xi$. Conversely, every tangent vector of $X_d$ gives a Jacobi field. This map is injective on $T X_d$, because outside $\Sigma$ the nearby lifts are recovered from the first $n$ derivatives of the harmonic maps. Hence $n_E=2\dim_\CC X_d=4d+2n^2$.

\subsection{The area nullity}
By \cite[Theorems 1.1 and 3.1]{EM}, which allow branch points, in genus zero $i_A=i_E$ and $n_A=n_E-n_E^T$. Here $n_E^T$ is the dimension of the space of tangential Jacobi fields of the energy. For the reader's convenience we recall the reason. For a normal field $s$ and a tangential field $\sigma$ the second variations of energy and area satisfy
\[
 \delta^2E(s+\sigma)=\delta^2A(s)+\kappa\int|\eta(s,\sigma)|^2
\]
with a constant $\kappa>0$, where $\eta$ is linear in $(s,\sigma)$ and $\eta(0,\sigma)$ is, up to complex conjugation, the $\bar\partial$-derivative of the $(1,0)$-part of $\sigma$ in $TC(B_1)$, see \cite[Section 2]{EM}. In genus zero $H^1(TC(B_1))=0$. So for each $s$ there is $\sigma(s)$, depending linearly on $s$, with $\eta(s,\sigma(s))=0$. In the variables $s$ and $\sigma-\sigma(s)$ the form $\delta^2E$ is the orthogonal sum of $\delta^2A$ and a nonnegative form whose null space consists of the tangential Jacobi fields. We show $n_E^T=6+2b$. On the regular set a real tangential field is $\xi=a\varphi_z+\bar a\varphi_{\bar z}$. The identity $\langle v_1,v_1\rangle=0$ to first order gives $\partial_{\bar z}a=0$. At a branch point of order $m$ we have $\varphi_z=z^mw$ with $w$ smooth and nonzero, by the harmonic map equation. The lines of $w$ and $\bar w$ are independent, as $w$ is isotropic. Thus $\xi$ extends smoothly exactly when $a$ has a pole of order at most $m$. Conversely each such meromorphic vector field gives a Jacobi field, since it does so off the branch points. By Riemann--Roch the space $H^0(TC(B_1))$ has real dimension $2(3+b)$. This proves the formula for $n_A$.

\section{Strata and the index}\label{sec:strata}
By a \emph{pattern} we mean the collection of nonempty labels $\lambda(x)$, without the positions of the points.

\begin{proposition}\label{prop:strata}
The locus in $X_d$ of a fixed pattern with $\ell$ ramification points is constructible of dimension at most $n(2n+1)+\ell$, that is, of codimension at least $D-\ell$. A dense open subset of each component of $X_d$ satisfies
\begin{equation}\label{eq:simple}
 B_1=\cdots=B_{n-1}=0,\qquad B_n\ \text{consists of $D$ distinct simple points.}
\end{equation}
\end{proposition}
\begin{proof}
The locus is constructible because by \eqref{eq:orders} the pattern is described by vanishing orders of the directrix. The dimension bound is Lemma~\ref{lem:orbits}, and $\dim X_d=2d+n^2=n(2n+1)+D$ by Theorem~\ref{th:A}. There are finitely many patterns, since the labels have $D$ boxes in total. The only pattern with $\ell=D$ is \eqref{eq:simple}.
\end{proof}

This answers the question preceding \cite[Theorem 6.4]{BM}, whether the locus $B_1=\cdots=B_{n-1}=0$ is dense in each component.

\begin{proof}[Proof of the index formula in Theorem \ref{th:C}]
For maps satisfying \eqref{eq:simple} the formula $i_A=(n-1)(4d-n)$ is \cite[Theorem 6.3]{BM}. Let $\varphi$ be arbitrary. By Proposition~\ref{prop:strata} its lift is a limit of lifts satisfying \eqref{eq:simple}, and the corresponding maps $\varphi_\nu$ converge smoothly to $\varphi$. Identify $\varphi_\nu^*TS^{2n}$ with $\varphi^*TS^{2n}$ by parallel transport along short geodesics. The Hessians of the energy then converge as quadratic forms on $H^1$ and have the same principal part. After a uniform shift, min--max shows that the ordered eigenvalues converge. Since $n_E=4d+2n^2$ for all these maps, no eigenvalue of $\varphi_\nu$ other than zero converges to zero. Hence $i_E(\varphi)=i_E(\varphi_\nu)$, and $i_A=i_E$ by \cite{EM}.
\end{proof}

\begin{remark}
Let $R=\sum_{j<n}(n-j)b_j$. Ball and Madnick prove
\[
 4d+2n^2-6-2b\le n_A\le4d+2n^2-6-2b+4R
\]
and
\[
 (n-1)(4d-n)-2R\le i_A\le(n-1)(4d-n),
\]
see \cite[Theorem 1.2]{BM} and, for the index, \cite[(6.2)]{BM} with the vanishing statements in the proofs of \cite[Theorems 6.1 and 6.3]{BM}. The bounds coincide for $R=0$. By Theorem~\ref{th:C} the lower bound for the nullity and the upper bound for the index are equalities for every full map. For $n=3$, $d=24$ and $B_1$ consisting of twelve simple points, for example, the bounds are $84\le n_A\le180$ and $138\le i_A\le186$, and the values are $n_A=84$, $i_A=186$.
\end{remark}

\section{Self-dual spaces and the Gaudin model}\label{sec:gaudin}
From now on $\g=\mathfrak{sp}_{2n}$. For a partition $\lambda$ with at most $n$ rows let $V_\lambda$ be the irreducible $\g$-module of highest weight $\lambda$, and let $W=V_{(1)}=\CC^{2n}$. All $V_\lambda$ are self-dual. The weight $\omega_k$ in \eqref{eq:label} is the $k$th fundamental weight.

\begin{proposition}\label{prop:LMV}
Let $x_1,\ldots,x_\ell$ be distinct points of $\CC$ and $\lambda_1,\ldots,\lambda_\ell$ nonempty partitions with at most $n$ rows and $\sum|\lambda_k|=D$. The $G$-orbits of maps in $X_d$ with $\lambda(x_k)=\lambda_k$ for all $k$ are in bijection with the joint eigenvalues of the Bethe algebra on $(V_{\lambda_1}\otimes\cdots\otimes V_{\lambda_\ell})^\g$. In particular such maps exist if and only if this space is nonzero. For general positions the number of orbits is the dimension of this space.
\end{proposition}
\begin{proof}
Let $U$ be the space of coordinates of the directrix, viewed as polynomials of degree at most $a_n=N-1+s$ with $s=\sum_jb_j$. By \eqref{eq:orders} and \eqref{eq:Ci} the Schubert partition of $U$ at $x_k$, with parts $e_{N-i}-(N-i)$, has successive differences equal to the Dynkin labels of $\lambda_k$ followed by the same labels in reverse order. This is the partition attached to $\lambda_k$ in \cite[(4.2)]{LMV} with shift zero. The sizes add up to $Ns$, the full degree of the Wronskian, so there is no ramification elsewhere. The minors of size $N-1$ of the Wronskian matrix, divided by their common factor, are the coordinates of the osculating hyperplane. The latter is the polar of the directrix. So $U$ is self-dual in the sense of \cite[Section 4.1]{LMV}.

Conversely, let $U$ be a self-dual space with these partitions. In general self-duality in \cite{LMV} means that $U$ equals the space $U^\dagger$ of divided Wronskians up to multiplication by a function determined by the shift. Since the shift is zero, this function is constant and $U=U^\dagger$. This gives an isomorphism $Q:V\to V^*$ taking the directrix $v$ to its osculating hyperplane, that is, $(Qv)(v^{(j)})=0$ for $j\le N-2$. Differentiating, $(Qv^{(i)})(v^{(j)})=0$ for $i+j\le N-2$. So $Q^t$ has the same property, and the eigenspace argument of Lemma~\ref{lem:orbits} shows that $Q^t$ is proportional to $Q$. As $N$ is odd, $Q$ is symmetric. In coordinates where $Q$ is standard the osculating flag satisfies $E_i^\perp=E_{N-i}$, so $E_n$ is horizontal. It is full, since a constant vector in it would be orthogonal to the spanning directrix. By Lemma~\ref{lem:orbits} the resulting lift is unique up to $G$. The proposition now follows from \cite[Theorem 4.5]{LMV} and, for the last assertion, \cite[Proposition 4.9]{LMV}.

For $D=0$ there are no points and the space of invariants is $\CC$. The directrix is a rational normal curve of degree $2n$, with the invariant symmetric form on $\mathrm{Sym}^{2n}\CC^2$, and there is one orbit.
\end{proof}

\begin{corollary}\label{cor:strata}
Every nonempty pattern with $\ell$ ramification points has codimension exactly $D-\ell$ in $X_d$.
\end{corollary}
\begin{proof}
Whether the space of invariants vanishes does not depend on the positions. The dimension is thus $n(2n+1)+\ell$.
\end{proof}

The proof of \cite[Theorem 4.5]{LMV} relies on Rybnikov's theorem \cite{R}. That theorem applies to the subspace of invariants, because the Gaudin algebra contains the center of the diagonal $U(\g)$ \cite[Proposition 2.3]{R}, which separates the isotypic components. The image of the Bethe algebra on the space of invariants is the Gaudin algebra of \cite{R}, and it contains the quadratic Gaudin Hamiltonians \cite[Section 2.1]{R}
\begin{equation}\label{eq:H}
 H_i=\sum_{j\ne i}\frac{\Omega_{ij}}{x_i-x_j}.
\end{equation}
Here $\Omega$ is the tensor Casimir, normalized so that the Casimir element acts on $V_\lambda$ by
\[
 c(\lambda)=\sum_{j=1}^n\lambda_j(\lambda_j+2n+2-2j).
\]
In particular $c(W)=2n+1$. On $V_\mu\subset V_\lambda\otimes W$ the operator $\Omega$ is the scalar $\frac12(c(\mu)-c(\lambda)-c(W))$.

\section{Monodromy of the Hamiltonians}\label{sec:mono}
Fix partitions $\alpha,\beta$ and $m\ge1$, and let
\[
 M=(V_\alpha\otimes W_1\otimes\cdots\otimes W_m\otimes V_\beta)^\g,\qquad W_i=W .
\]
Place $V_\alpha$ at $x_0=0$, $V_\beta$ at $x_{m+1}=1$ and $W_i$ at $x_i$. The points $x_1,\ldots,x_m$ move in the space of ordered distinct points of $\CC\setminus\{0,1\}$.

\begin{theorem}\label{th:mono}
For general positions the operators $H_1,\ldots,H_m$ on $M$ have simple joint spectrum. If $M\neq0$, the monodromy group acts transitively on their joint eigenlines, over the open set of positions where the joint spectrum is simple.
\end{theorem}

The theorem concerns complex monodromy. Over the real points of the moduli space of configurations the monodromy is described by Halacheva, Kamnitzer, Rybnikov and Weekes \cite{HKRW} through the action of the cactus group on crystals. That action is not transitive in general, see Remark~\ref{rem:real}.

The proof occupies this section. We use invariant Hermitian metrics for the compact form. All $\Omega_{ij}$ are Hermitian.

\subsection{Degeneration to paths}
Put $r_i=x_i/x_{i+1}$ for $1\le i\le m$. The operators $J_i=x_iH_i$, $1\le i\le m$, are regular near $r=0$, because
\[
 J_i=\Omega_{0i}+\sum_{1\le j<i}\frac{\Omega_{ij}}{1-r_j\cdots r_{i-1}}-\sum_{j>i}\frac{r_i\cdots r_{j-1}}{1-r_i\cdots r_{j-1}}\,\Omega_{ij}.
\]
At $r=0$ we get $J_i=\sum_{j<i}\Omega_{ij}$. These operators are diagonalized by the successive decomposition of $V_\alpha\otimes W_1\otimes W_2\otimes\cdots$. By the Weyl character formula $V_\lambda\otimes W$ is the multiplicity-free sum of the $V_\mu$ for which $\mu$ is a partition with at most $n$ rows obtained from $\lambda$ by adding or removing one box. So $M$ has a basis, up to scalars, indexed by the \emph{paths}
\[
 \alpha=\lambda^0,\lambda^1,\ldots,\lambda^m=\beta ,
\]
in which consecutive partitions differ by one box. On the line of a path, $J_i$ has the eigenvalue
\begin{equation}\label{eq:step}
 \begin{cases}\lambda_j+1-j&\text{if a box is added to row $j$ of $\lambda=\lambda^{i-1}$,}\\-\lambda_j-2n-1+j&\text{if a box is removed from row $j$ of $\lambda=\lambda^{i-1}$.}\end{cases}
\end{equation}
For a given $\lambda$ these numbers are distinct. The values for additions are at least $1-n$ and those for removals at most $-n-2$. Hence the joint spectrum is simple at $r=0$, and therefore at general positions. We also see that $M\ne0$ if and only if a path exists.

\subsection{Moving one ratio}
Let $1\le i\le m-1$ and let $r_i$ vary while all other ratios are zero. Only $J_i$ and $J_{i+1}$ change, and their sum is constant. The variation preserves the subspace of $M$ spanned by the paths with given $\lambda^k$, $k\ne i$. With $\lambda=\lambda^{i-1}$ and $\nu=\lambda^{i+1}$ it is
\[
 \mathcal B_{\lambda\nu}=\Hom_\g(V_\nu,V_\lambda\otimes W_i\otimes W_{i+1}),
\]
and on it
\begin{equation}\label{eq:pencil}
 J_i=A+tB,\qquad A=\Omega_{V_\lambda,W_i},\quad B=\Omega_{W_i,W_{i+1}},\quad t=\frac{r_i}{r_i-1}.
\end{equation}

\begin{lemma}\label{lem:pencil}
If $\mathcal B_{\lambda\nu}\ne0$, the characteristic polynomial of $A+tB$ on $\mathcal B_{\lambda\nu}$ is irreducible over $\CC(t)$.
\end{lemma}
\begin{proof}
Let $S$ be the flip of $W_i$ and $W_{i+1}$. The three summands of $W\otimes W$ have highest weights $(2),(1,1),0$, and $\Omega$ acts on them by $1,-1,-(2n+1)$. Hence $B=S-E$, where $E$ is $2n$ times the orthogonal projection to the invariant line of $W\otimes W$. The total Casimir gives
\begin{equation}\label{eq:total}
 A+SAS+B=\gamma,\qquad\gamma=\tfrac12\big(c(\nu)-c(\lambda)\big)-c(W).
\end{equation}

\emph{Case $\nu\ne\lambda$.} Then $E=0$ and $\dim\mathcal B_{\lambda\nu}\le2$, since at most the order of the two steps can be chosen. In dimension two let $a,a'$ be the eigenvalues of $A$. By \eqref{eq:step} we have $|a-a'|>1$. For two additions in rows $j<k$ that can be made in either order we need $\lambda_j>\lambda_k$, and two removals are similar. An addition and a removal differ by at least three. Multiplying \eqref{eq:total} by $S$ we get $AS+SA=\gamma S-1$. If $S$ were diagonal in the eigenbasis of $A$, this would give $2a,2a'\in\{\gamma-1,\gamma+1\}$, a contradiction. The discriminant of the characteristic polynomial is
\[
 \big((a-a')+t(S_{11}-S_{22})\big)^2+4t^2|S_{12}|^2 ,\qquad S_{12}\ne0 ,
\]
which has two simple zeros. So it is not a square, and the polynomial is irreducible.

\emph{Case $\nu=\lambda$.} Then $\gamma=-c(W)$ and $E=ee^*$ on $\mathcal B_{\lambda\lambda}$, with $\|e\|^2=2n$ and $Se=-e$. Under $\mathcal B_{\lambda\lambda}\cong\End_\g(V_\lambda\otimes W)$ the vector $e$ corresponds to a multiple of the identity. So it has a nonzero component in each eigenline of $A$. The eigenvalues of $A$ are distinct, and $e$ is a cyclic vector for $A$. Put
\[
 X=A+\tfrac12c(W),\qquad Y=X+\tfrac12B,\qquad u=t-\tfrac12 .
\]
Up to a scalar $A+tB$ is $Y+uB$. Since $S$ commutes with $B$, \eqref{eq:total} gives $SYS=-Y$. A subspace containing $e$ and stable under $S$ and $Y$ is stable under $E$, $B$ and $A$. It is therefore the whole space.

Let $p$ and $k$ be the dimensions of the $(+1)$- and $(-1)$-eigenspaces of $S$. In block form
\[
 Y=\begin{pmatrix}0&T\\T^*&0\end{pmatrix},\qquad B=\begin{pmatrix}1&0\\0&-1-ee^*\end{pmatrix}.
\]
Put $\mathcal C=T^*T$ and let $U$ be the span of the $\mathcal C^je$, $j\ge0$. Then $TU\oplus U$ is stable under $S$ and $Y$ and contains $e$, so $U$ is the whole $(-1)$-eigenspace. Hence the Hermitian operator $\mathcal C$ has distinct eigenvalues and $e$ has nonzero components in all its eigenlines. It follows that the polynomials
\[
 f(v)=\det(v-\mathcal C),\qquad g(v)=e^*\operatorname{adj}(v-\mathcal C)\,e
\]
have no common zero. Their degrees are $k$ and $k-1$, and their leading coefficients $1$ and $2n$.

Let $\chi$ be the variable of the characteristic polynomial, and put $w=\chi-u$, $v=\chi^2-u^2$. On $w\ne0$ this is an invertible change of coordinates, since $u=(v-w^2)/(2w)$. By a Schur complement
\[
 \det(\chi-Y-uB)=w^{p-k}\det(v-\mathcal C+uw\,ee^*)=w^{p-k}\Big(f(v)+\frac{v-w^2}2\,g(v)\Big).
\]
The last factor is primitive as a polynomial in $w$ over $\CC[v]$, because $f$ and $g$ are coprime. It is irreducible, because $w^2=v+2f(v)/g(v)$ has a simple pole at $v=\infty$ on the right side, with leading term $(1+\frac1n)v$, and so the right side is not a square in $\CC(v)$. Therefore the characteristic polynomial is irreducible after inverting $w$. It remains to see that $w$ is not a factor. For $u=-\frac12$ the operator $Y+uB$ is $X$. By \eqref{eq:step} the eigenvalues of $X$ are at least $\frac32$ or at most $-\frac32$. So $\chi=u=-\frac12$ is not a root. Since $k\ge1$, the irreducible factor found above is not a unit, and the characteristic polynomial is irreducible in $\CC[\chi,u]$. It is monic in $\chi$, so it is irreducible over $\CC(u)=\CC(t)$ by Gauss's lemma.
\end{proof}

\subsection{Loops in the space of configurations}
On the axis where only $r_i$ varies, the whole joint spectrum is simple except for finitely many values of $r_i$, because it is simple at $r=0$. By Lemma~\ref{lem:pencil} the continuation along loops based at $r_i=0$ on this axis acts transitively on the paths in each $\mathcal B_{\lambda\nu}$. Finitely many loops suffice. By compactness a translation of all of them by the same small generic vector stays in the locus of simple spectrum. A generic translation moves the loops off the coordinate hyperplanes $r_k=0$, so that the points $x_1,\ldots,x_m$ are distinct and different from $0$ and $1$. The translation identifies the eigenlines at the new base point with the paths. Therefore a monodromy orbit on the set of paths contains, with each path, all paths obtained by changing one intermediate partition $\lambda^i$, $1\le i\le m-1$.

\subsection{Connecting the paths}
Give a partition $\kappa$ the height $|\kappa\mathbin{\triangle}\beta|$. Along a path the height changes by one in each step. Suppose that $\kappa=\lambda^i$ is a local maximum of the height, of height $h\ge2$. If $\lambda^{i-1}\ne\lambda^{i+1}$, let $\kappa'$ be obtained from $\kappa$ by making both of the corresponding changes. It consists of the boxes contained in at least two of $\lambda^{i-1},\lambda^{i+1},\beta$, so it is a partition, and its height is $h-2$. If $\lambda^{i-1}=\lambda^{i+1}$, let $\kappa'$ be any neighbor of this partition of height $h-2$. In both cases we may replace $\kappa$ by $\kappa'$. This lowers the total height of the path. After finitely many replacements there is no local maximum of height at least two in the interior of the path.

The height is zero at the end of the path. So a step from positive height upwards would be followed by an interior local maximum of height at least two. Hence the resulting path descends from $\alpha$ to $\beta$ in $|\alpha\mathbin{\triangle}\beta|$ steps and then alternates between $\beta$ and neighbors of $\beta$. The neighbors can be changed to a fixed one. It remains to connect any two shortest paths from $\alpha$ to $\beta$. We use induction on the length. If the first steps are $\kappa_1\ne\kappa_2$, then as above there is a common neighbor $\kappa'$ of $\kappa_1,\kappa_2$ which is two steps closer to $\beta$ than $\alpha$. By induction the paths can be changed to pass through $\kappa_1,\kappa'$ and $\kappa_2,\kappa'$ and to agree afterwards. Then one replacement connects them. This completes the proof of Theorem~\ref{th:mono}.\qed

\begin{lemma}\label{lem:walk}
A path of length $m$ from $\alpha$ to $\beta$ exists if and only if $m\ge|\alpha\mathbin{\triangle}\beta|$ and $m\equiv|\alpha|+|\beta|$ modulo $2$.
\end{lemma}
\begin{proof}
The conditions are necessary. A shortest path goes from $\alpha$ to $\alpha\cap\beta$ and then to $\beta$. It can be lengthened by steps back and forth.
\end{proof}

\section{Proof of Theorems \ref{th:B} and \ref{th:D}}\label{sec:proofD}
\subsection{Codimension}
We describe $\lambda(x)$ by the derivative of the lift. In a graph chart of $Z$ around the value at $x$ a frame of $P_1$ and its derivative are
\[
 \Phi=\begin{pmatrix}1_n\\y^t\\Y\end{pmatrix},\qquad \Phi'=\begin{pmatrix}0\\1\\-y\end{pmatrix}(y')^t ,
\]
where $y$ is a vector of $n$ functions. The formula for $\Phi'$ is the horizontal equation. Let $\rho=(y')^t$, a row of functions. For a section $\Phi a$ with $\rho a=0$ we have $(\Phi a)'=\Phi a'$. By induction $P_{i+1}$ is the saturation of the common kernel of $\rho,\rho',\ldots,\rho^{(i-1)}$. Let $k_1<\cdots<k_n$ be the vanishing orders at $x$ of the space spanned by the entries of $\rho$. As in the proof of \eqref{eq:orders}, comparing the orders of the $i\times i$ minors gives $\sum_{j\le i}(k_j-j+1)=\sum_{j\le i}(i+1-j)\ord_xB_j$, hence
\begin{equation}\label{eq:kvan}
 k_i=i-1+\sum_{j\le i}\ord_xB_j=i-1+\lambda(x)_{n+1-i}.
\end{equation}

Let $Y_{\alpha\beta}$ be the locus in Theorem~\ref{th:D}. By \eqref{eq:kvan} the condition $\lambda(p)\supseteq\alpha$ says that in the matrix of the first $n+\alpha_1$ Taylor coefficients of $\rho$ at $p$ the rank of the first $i-1+\alpha_{n+1-i}$ columns is at most $i-1$, for $1\le i\le n$. The matrices with this property form an irreducible closed subset of codimension $|\alpha|$ of the space of all matrices. On matrices of full rank it is a Schubert condition. In general put $c_i=i-1+\alpha_{n+1-i}$, and let $L_i$ be the space of row vectors annihilating the first $c_i$ columns. The condition is $\dim L_i\ge n+1-i$ for all $i$. Since $L_n\subset\cdots\subset L_1$, it holds if and only if there is a flag $K_n\subset\cdots\subset K_1=\CC^n$ with $\dim K_i=n+1-i$ and $K_i\subset L_i$. For a fixed flag these are $\sum_ic_i=\frac{n(n-1)}2+|\alpha|$ independent linear conditions. So the set is the image of a vector bundle over the flag variety, of dimension $\frac{n(n-1)}2$. A general member has full rank and determines the flag. Hence the pair of conditions at $p$ and $q$ is the preimage of a closed subset of codimension $|\alpha|+|\beta|$ in a smooth variety, and every component of $Y_{\alpha\beta}$ has codimension at most $|\alpha|+|\beta|$ in $X_d$.

On the other hand, a pattern in $Y_{\alpha\beta}$ has at most $m$ ramification points different from $p$ and $q$, with equality only if $\lambda(p)=\alpha$, $\lambda(q)=\beta$ and all other labels are single boxes. By Lemma~\ref{lem:orbits} its locus has dimension at most $n(2n+1)$ plus the number of these moving points. Since $\dim X_d-|\alpha|-|\beta|=n(2n+1)+m$, every component of $Y_{\alpha\beta}$ has exactly this dimension. The locus $Y^\circ_{\alpha\beta}$, where equality holds, is dense in $Y_{\alpha\beta}$. Moreover each component of $Y_{\alpha\beta}^\circ$ dominates the space of positions of the $m$ points. In particular $Y_{\alpha\beta}$ is empty if $m<0$.

\subsection{Existence and irreducibility}
Choose the coordinate on $\PP^1$ such that $p=0$ and $q=1$. By Proposition~\ref{prop:LMV} the locus $Y^\circ_{\alpha\beta}$ is nonempty if and only if $(V_\alpha\otimes W^{\otimes m}\otimes V_\beta)^\g\ne0$. Empty labels contribute trivial factors, which do not matter. Since $D$ is even, Lemma~\ref{lem:walk} shows that this is the case if and only if $m\ge|\alpha\mathbin{\triangle}\beta|$.

Assume this. If $m=0$, then $\alpha=\beta$, the space of invariants is a line, and $Y^\circ_{\alpha\beta}$ is a single orbit. Let $m\ge1$. Let $\mathcal S$ be the space of ordered positions $(x_1,\ldots,x_m)$ in $\CC\setminus\{0,1\}$ at which the joint spectrum of the $H_i$ is simple, and let $\widetilde{\mathcal S}\to\mathcal S$ be the finite \'etale covering whose fiber is the set of joint eigenlines. By Theorem~\ref{th:mono} $\widetilde{\mathcal S}$ is connected. It is smooth, hence irreducible. The Bethe algebra is commutative, so each of these lines is an eigenline of the Bethe algebra, and different lines have different eigenvalues. By Proposition~\ref{prop:LMV} the points of $\widetilde{\mathcal S}$ correspond to the orbits in $Y^\circ_{\alpha\beta}$ with ordered simple points in $\mathcal S$.

We show that this correspondence is algebraic over a dense open subset of $\widetilde{\mathcal S}$. In \cite[Section 4.2 and Theorem 4.5]{LMV} the space $U$ is the space of polynomial solutions of a linear differential operator of order $N$. Its coefficients are obtained from the eigenvalues of the Bethe algebra on the line and from logarithmic derivatives of explicit products of powers of $x-x_k$. They are regular functions on $\widetilde{\mathcal S}$ locally. Since the degree of the solutions is bounded, $U$ is the common kernel of linear equations with regular coefficients. The dimension of this kernel is $N$ at every point, so locally finitely many of the equations define it. Therefore $U$ is an algebraic subbundle of rank $N$ over $\widetilde{\mathcal S}$. The symmetric form on $U^*$ which defines self-duality is unique up to scalar and is also the solution of linear equations. The bases of $U$ in which it is standard up to scalar, modulo common scalars, form a torsor $\mathcal T$ over $\widetilde{\mathcal S}$ under $\mathrm{PO}_N=\mathrm{SO}_N$. This group is connected and $\widetilde{\mathcal S}$ is irreducible, so $\mathcal T$ is irreducible. A point of $\mathcal T$ determines the directrix, and the $n$th osculating bundle gives the lift. This is algebraic, since the common divisor of the osculating minors is prescribed by the labels and can be divided out in the family. We obtain a morphism from $\mathcal T$ to $Y^\circ_{\alpha\beta}$ whose image consists of all maps with positions in $\mathcal S$. The image is irreducible. It is dense, because each component of $Y^\circ_{\alpha\beta}$ dominates the space of positions. This proves Theorem~\ref{th:D}.

For $\alpha=\beta=\emptyset$ we have $Y_{\alpha\beta}=X_d$, $m=D$, and the condition is $D\ge0$. This is Theorem~\ref{th:B}.\qed

\begin{proposition}\label{prop:three}
Let $\varrho=(n,n-1,\ldots,1)$ and $D=2|\varrho|+2$. For three distinct fixed points $p_1,p_2,p_3$ the locus $\lambda(p_1)\supseteq\varrho$, $\lambda(p_2)\supseteq\varrho$, $\lambda(p_3)\supseteq(2)$ in $X_d$ has exactly $n$ irreducible components.
\end{proposition}
\begin{proof}
The three labels use all $D$ boxes. So the inclusions are equalities and there is no other ramification. The module $V_{(2)}$ is the adjoint representation. The multiplicity of $V_\varrho$ in $V_\varrho\otimes\g$ is the number of nonzero Dynkin labels of $\varrho$, which is $n$. By Proposition~\ref{prop:LMV} there are $n$ orbits for general positions. All triples of distinct points are equivalent under automorphisms of $\PP^1$, so there are $n$ orbits for every triple. They have the same dimension and are therefore the irreducible components.
\end{proof}

\section{The boundary of the generic stratum}\label{sec:boundary}
For a nonempty partition $\alpha$ let $Z_\alpha\subset X_d$ be the set of maps with $\lambda(x)\supseteq\alpha$ for some $x\in\PP^1$.

\begin{proposition}
$Z_\alpha$ is closed. It is nonempty if and only if $D\ge2|\alpha|$, and it is then irreducible of codimension $|\alpha|-1$.
\end{proposition}
\begin{proof}
The incidence variety of pairs $(x,\varphi)$ with $\lambda(x)\supseteq\alpha$ is closed in $\PP^1\times X_d$ and is homogeneous over $\PP^1$ under the automorphisms of the source. By Theorem~\ref{th:D} with $\beta=\emptyset$ its fibers are irreducible of codimension $|\alpha|$, and nonempty if and only if $D-|\alpha|\ge|\alpha|$. The stabilizer of a point of $\PP^1$ is connected, so the incidence variety is irreducible. The projection to $X_d$ is proper with finite fibers.
\end{proof}

By \eqref{eq:label} the supports of $B_1,\ldots,B_j$ have nonempty union exactly on $Z_{\omega_{n+1-j}}$. In particular:

\begin{corollary}
The locus of branched maps in $X_d$ is empty for $D<2n$, that is, for $d<n(n+3)/2$. Otherwise it is irreducible of codimension $n-1$.
\end{corollary}

\begin{corollary}
For $D\ge4$ the complement in $X_d$ of the stratum \eqref{eq:simple} has exactly two irreducible components, the divisors $Z_{(1,1)}$ and $Z_{(2)}$. For $D\le2$ the complement is empty.
\end{corollary}
\begin{proof}
The complement consists of the maps with a label of at least two boxes. Such a label contains $(1,1)$ or $(2)$. The two divisors are different, because by Theorem~\ref{th:D} their general members have different labels.
\end{proof}

At a general point of $Z_{(1,1)}$ the divisor $B_{n-1}$ is a simple point and $B_j=0$ for $j<n-1$. At a general point of $Z_{(2)}$ two points of $B_n$ have come together and $B_j=0$ for $j<n$.

\section{Four ramification points}\label{sec:four}
In the first case with nontrivial monodromy the covering can be computed.

\begin{proposition}
Let $D=4$. The monodromy group of the three $G$-orbits of maps with four given simple points, as the ordered points move, is the symmetric group $S_3$. The smooth projective model of the corresponding covering of the line of cross-ratios has genus one.
\end{proposition}
\begin{proof}
Under a change of coordinate $x\mapsto(ax+b)/(cx+d)$ of determinant one, the operator $H_i$ becomes
\[
 (cx_i+d)^2H_i-c(cx_i+d)\sum_{j\ne i}\Omega_{ij}.
\]
The last sum is a scalar on invariants, so the joint eigenlines do not change. We move the points to $0,r,1,\infty$. The second Hamiltonian multiplied by $r$ is then $A+tB$ with $A=\Omega_{12}$, $B=\Omega_{23}$, $t=r/(r-1)$. A basis of the three-dimensional space of invariants is given by the products $\omega_{12}\omega_{34}$, $\omega_{13}\omega_{24}$, $\omega_{14}\omega_{23}$ of the symplectic form $\omega$. With $\Omega=S-E$ as in Lemma~\ref{lem:pencil} and $a=2n+1$ one finds
\[
 A=\begin{pmatrix}-a&-1&1\\0&0&1\\0&1&0\end{pmatrix},\qquad
 B=\begin{pmatrix}0&1&0\\1&0&0\\1&-1&-a\end{pmatrix},
\]
\[
 \det(\chi-A-tB)=\chi^3+a(1+t)\chi^2+\big((a^2-1)t-(t-1)^2\big)\chi-a(t-1)^2(t+1).
\]
This is irreducible by Lemma~\ref{lem:pencil}, with $\lambda=\nu=(1)$. Its discriminant in $\chi$ has degree $6$ in $t$ with leading coefficient $64n^2(n+1)^2$, and the discriminant of that polynomial is
\[
 -2^{58}n^6(n-1)^8(n+1)^6(n+2)^8(2n+1)^8(n^2+n+1)^9\ne0 .
\]
So there are six simple branch points. The points $t=0,1,\infty$ are not among them, since $A$, $A+B$ and $B$ have simple spectrum. The monodromy group is transitive and contains a transposition, so it is $S_3$. By Riemann--Hurwitz the genus $\mathsf g$ satisfies $2\mathsf g-2=-6+6$.
\end{proof}

\begin{remark}\label{rem:real}
The six branch points are not real. Their number of real points does not depend on the real parameter $n\ge2$, because the last discriminant and the leading coefficient do not vanish, and for $n=2$ it is zero by Sturm's theorem. So for real $t$ the three eigenvalues of the Hermitian operator $A+tB$ remain distinct. Following $t$ once around the real projective line reverses their order and fixes the middle eigenline. The real monodromy has orbits of lengths one and two, and Theorem~\ref{th:mono} requires loops around nonreal points.
\end{remark}

\subsection*{Disclosure}
OpenAI Codex contributed to the mathematical arguments and drafted earlier versions. Anthropic's Claude checked the arguments, carried out independent computations and prepared this version. The paper has not been reviewed by an independent human expert.

\end{document}